\documentclass[11pt,letterpaper]{amsart}
\usepackage[hmargin=1.18in,vmargin=1.01in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,amsthm,microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{174862}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,hypertexnames=false,pdfauthor={}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\E}{\mathbb E}

\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}

\newcommand{\cL}{\mathcal L}

\DeclareMathOperator{\Var}{Var}

\DeclareMathOperator{\TV}{TV}

\DeclareMathOperator{\supp}{supp}

\begin{document}
\title[Inverse entropy power below the first torsion scale]{An Inverse Entropy Power Theorem below the First Torsion Scale}
\hypersetup{pdftitle={An Inverse Entropy Power Theorem below the First Torsion Scale}}
\date{Preprint, December 2026}
\begin{abstract}
Let \(X,Y\) be independent discrete random variables in an abelian
group, with \(H(X)\le H(Y)\), and put \(N(X)=e^{2H(X)}\). Suppose
\(H(X)\to\infty\) and \(e^{H(Y)}=o(q)\), where \(q\) is the
least finite order of a nonzero group element and is infinite in
torsion-free groups. We prove that
\(N(X+Y)-N(Y)\ge (1-o(1))N(X)\). If the ratio of the two sides
tends to one, both laws approach rounded Gaussians in total
variation on translates of a common cyclic subgroup, with the
same step and with scales determined by their entropies. This
holds without moment assumptions, even when \(N(X)/N(Y)\to0\).
In that regime we recover the step from sums of copies of \(X\)
and bound Fisher information along its cosets to identify \(Y\).
For arrays of at least two independent inputs \(X_i\) with
\(\min_i H(X_i)\to\infty\), put
\(P=\sum_i N(X_i)\) and \(B=P-\max_i N(X_i)\). If
\(\sqrt P=o(q)\) and \(N(\sum_i X_i)=P+o(B)\), then after
discarding inputs of total power \(o(B)\), one step works
simultaneously for sums over all nonempty subsets of the remaining inputs.
\end{abstract}
\maketitle

{\small\noindent AI use: This paper was written by GPT-6.3 Astra through interactive prompting by Roelof van Dijk. All mathematical novelty should be attributed to the LLM.\par}
\section{The smaller entropy power}

How much entropy does a small independent summand add to a large
one? For real Gaussians with standard deviations \(\tau\le\sigma\),
the gain in differential entropy is
\(\frac12\log(1+\tau^2/\sigma^2)\). When \(\tau/\sigma\to0\),
even the entire gain tends to zero. To recognize Gaussian inputs
from their sum, one must measure the error on this shrinking scale.
For discrete inputs one must also recover the spacing and positions
of the large atoms from the addition law.

The abelian group \(G\) may vary along the sequence. Let \(q(G)\)
be the least finite order of a nonzero element, or \(\infty\) if
\(G\) is torsion-free. All discrete laws have countable support
and finite Shannon entropy \(H\) in nats. Put
\[
 N(X)=e^{2H(X)},\qquad s_X=e^{H(X)}/\sqrt{2\pi e}.
\]
For \(Z\) of standard normal law \(\gamma\), the differential
entropy of \(s_X Z\) is \(H(X)\). We round to the nearest integer
and use \(\TV\) for half the variation norm.

\begin{theorem}\label{main}
Let \(X,Y\) be independent with \(H(X)\le H(Y)\), and suppose
\[
 H(X)\longrightarrow\infty,\qquad
 \log q(G)-H(Y)\longrightarrow\infty .
\]
Then
\[
 \liminf\frac{N(X+Y)-N(Y)}{N(X)}\ge1.
\]
If the ratio tends to one, then for all sufficiently large indices
there are \(a,b,d\in G\), depending on the index, with \(d\ne0\),
such that
\begin{align*}
 \TV(X,a+\lfloor s_X Z\rceil d)&\longrightarrow0,\\
 \TV(Y,b+\lfloor s_Y Z\rceil d)&\longrightarrow0 .
\end{align*}
In particular \(\operatorname{ord}(d)/s_Y\to\infty\), with
infinite order allowed.
\end{theorem}

\subsection{The scale of the conclusion}
\label{sec:scale}
The constant one is sharp even for inputs of arbitrarily different
sizes. Let \(A_t=\lfloor tZ\rceil\) and let \(A'_u\) be an
independent rounding at scale \(u\). In Section~\ref{sec:sharp}
we prove
\[
 \frac{N(A_t+A'_u)-N(A'_u)}{N(A_t)}
 =1+O(t^{-2})\qquad (u\ge t\ge1).
\]
The error bound depends only on the smaller scale.

An \(o(1)\) error in entropy alone would give a false inverse
statement. Let \(X,Y\) be independent uniforms on integer intervals
of lengths \(\lfloor\sqrt L\rfloor\) and \(L\), respectively.
Counting the sites of the sum interval gives
\(H(X+Y)=\log L+o(1)\). The Gaussian prediction
\(F(H(X),H(Y))\), where \(F(x,y)=\frac12\log(e^{2x}+e^{2y})\),
also equals \(\log L+o(1)\). Yet the
law of \(Y\) stays a fixed distance from every translated rounded
Gaussian at scale \(s_Y\). Even a unit
step puts at most \(\Pr(|Z|\le\sqrt{2\pi e}/2)+o(1)\) of the Gaussian
in any such interval, and a larger integer step cannot do better.

\subsection{One step for many summands}
Suppose that we split a sum into two blocks and apply
Theorem~\ref{main}. If we change the split, will we recover
the same step? Can we still recognize the law of a single
summand whose share of the total entropy power tends to zero?

In each row, let \((X_i)_{i\in I}\) be a finite family of
independent inputs in \(G\), with \(|I|\ge2\). For \(J\subseteq I\)
write
\[
 S_J=\sum_{i\in J}X_i,\quad p_i=N(X_i),\quad P_J=\sum_{i\in J}p_i,
 \qquad S=S_I,\quad P=P_I .
\]
The analogue of the smaller power in Theorem~\ref{main} is
\[
 B=P-\max_{i\in I}p_i .
\]
For \(s>0\) let \(\Gamma(a,d,s)\) be the law of \(a+\lfloor sZ\rceil d\).
For each nonempty block \(J\) define the predicted scale and the
distance to a rounded Gaussian of that scale with step \(d\) by
\[
 s(J)=\sqrt{P_J/(2\pi e)},\qquad
 D_d(J)=\inf_{a\in G}\TV(S_J,\Gamma(a,d,s(J))).
\]
We measure both errors by
\[
 \Delta_d(J)=\left|\frac{N(S_J)}{P_J}-1\right|+D_d(J).
\]
The origin may depend on \(J\). We choose the step before choosing
the block.

\begin{theorem}\label{common}
Suppose \(\min_{i\in I}H(X_i)\to\infty\) and
\(\log q(G)-\frac12\log P\to\infty\). Then
\[
                         N(S)\ge P-o(B).
\]
If \(N(S)=P+o(B)\), there is a nonzero step \(d\) in each
sufficiently late row with the following two properties.

\emph{Large blocks.} For each fixed \(c>0\),
\begin{equation}\label{largeblocks}
 \sup_{J\subseteq I:\,P_J\ge cB}\Delta_d(J)\longrightarrow0 .
\end{equation}
An empty supremum here is zero.

\emph{All blocks after deletion.} There is a set \(E\subset I\)
with \(P_E=o(B)\) such that
\begin{equation}\label{allblocks}
 \sup_{\varnothing\ne J\subseteq I\setminus E}\Delta_d(J)\longrightarrow0 .
\end{equation}
Any two sequences of steps satisfying \eqref{largeblocks} agree
up to sign eventually.
\end{theorem}

For \(n\) inputs of equal entropy, \(B=(1-1/n)P\). Thus ordinary
near equality \(N(S)/P\to1\) suffices. As \(n\to\infty\), we may
omit \(o(n)\) inputs and use the same step for every remaining
singleton and every sum of the retained inputs. With two inputs
\(B\) is the smaller power and neither input can be omitted.
The intervals in Section~\ref{sec:scale} show why an error \(o(P)\)
would be too large when one input dominates.

The proof is in Section~\ref{sec:common}. Corollary~\ref{weightedinputs}
there allows inputs of bounded entropy provided their total power
below each fixed entropy cutoff is \(o(B)\).

\subsection{The role of torsion}
Consider first Theorem~\ref{main}.
The hypothesis involves only the inputs. If the power ratio in the
theorem stays bounded, then \(H(X+Y)\le H(Y)+O(1)\), so the sum
also stays below the first torsion scale. On the other hand,
independent uniform laws on a group of prime order give zero gain,
even as the order tends to infinity.

To see precisely where a condition on the sum would enter, put
\(R=(N(X+Y)-N(Y))/N(X)\). Then
\[
 0\le H(X+Y)-H(Y)
 =\tfrac12\log\bigl(1+R\,N(X)/N(Y)\bigr)\le\tfrac12\log(1+R).
\]
Both a subsequence violating the lower bound and a sequence
approaching equality have bounded \(R\). Thus in either case
\(\log q(G)-H(X+Y)\to\infty\) follows from the hypotheses.
For general inputs this implication fails. Let
\(p\) run through the primes, set \(m=\lfloor\sqrt p\rfloor\), and
take independent uniforms on \(\{0,\ldots,m-1\}\) and
\(m\cdot\{0,\ldots,m-1\}\) in \(\Z/p\Z\).
Both input entropies equal \(\log m\), yet their sum is uniform
on \(m^2\) sites and has entropy \(\log p-o(1)\).

\subsection{Related results and proof strategy}
Tao \cite[Section 6]{Tao} obtained the asymptotic half-bit bound
for identically distributed high-entropy inputs in torsion-free
groups. Wang \cite[Section 1]{Wang} treats unequal inputs in
torsion-free groups and prime cycles. The estimate in
\cite[Theorem 1]{Sorted} gives Gaussian stability of the sorted
mass profiles when the gain over the mean input entropy approaches
half a bit. In that case the input entropy difference tends to zero.
El Fartass, Gavalakis and Kontoyiannis \cite[Section 1]{EGKdisc}
obtain quantitative stability on integer lattices under regularity,
log-concavity and comparability hypotheses.

Our inverse theorem recovers the
locations of the atoms in the original group at arbitrarily
unequal entropy scales. The proof of the lower bound for groups
with torsion also gives the uniform estimate needed for the
array result in Corollary~\ref{array}.

Section~\ref{sec:sharp} establishes sharpness directly for rounded
Gaussians. The proof of Theorem~\ref{main} then proceeds in three stages.

\emph{Comparable scales, Sections~\ref{sec:sorted}--\ref{sec:rectify}.}
On the integers, rearrangement identifies the sorted masses.
Near equality in the rearrangement bound then forces the superlevel
sets to lie almost entirely in arithmetic progressions with the same
step. We transfer this argument to the original group by embedding
finite sets carrying almost all of each law into the integers.

\emph{The relative lower bound, Sections~\ref{sec:shift}--\ref{sec:dyadic}.}
When \(N(X)/N(Y)\to0\), we add enough copies of \(X\) to reach
a fixed fraction of \(N(Y)\). To control the accumulated error
over an unbounded number of doublings, we find one approximate
period and use it at every subsequent doubling.

\emph{Unequal scales, Sections~\ref{sec:small}--\ref{sec:return}.}
Two copies of \(X\) suffice to recover its step. The difficulty
is that the error in this approximation can exceed the entropy
gain we seek to explain. We condition on the overlap with a
Gaussian law and use mutual information to bound the Fisher
information of \(Y\) along the cosets of the recovered step.
Working on the cosets keeps this estimate valid even when the
probability of wrapping around a finite cycle exceeds the gain.

For Theorem~\ref{common}, the full sum fixes the step up to sign.
We test each small block by adding it to a large sum with this
step. The partition estimate \eqref{partitionerror} controls the
total error of these tests.

\section{Sharpness for rounded Gaussians}\label{sec:sharp}

Both \(N(X+Y)\) and \(N(Y)\) can be much larger than their
difference. We bound the rounding error in each by an absolute
constant. Write
\(\cL(W)\) for the law of \(W\), \(D(P\Vert Q)\) for relative
entropy and \(h\) for differential entropy in nats.

\begin{prop}\label{rounding}
Let \(A_t=\lfloor tZ\rceil\) and \(A'_u=\lfloor uZ'\rceil\),
where \(Z,Z'\) are independent standard normals. Then
\[
 N(A_t+A'_u)=2\pi e(t^2+u^2)+O(1),
 \qquad
 N(A'_u)=2\pi e u^2+O(1)
\]
uniformly for \(u\ge t\ge1\). In particular,
\[
 \frac{N(A_t+A'_u)-N(A'_u)}{N(A_t)}
 =1+O(t^{-2}).
\]
\end{prop}
\begin{proof}
\emph{The variance of a rounded Gaussian.}
For a single summand we have
\[
 H(A_t)\ge h(tZ),\qquad \Var A_t=t^2+O(1).
\]
The first inequality follows because the conditional differential
entropy within a unit cell is at most zero. For the second, the
rounding error \(e(x)=\lfloor x\rceil-x\) is bounded and periodic
with mean zero. Its primitive is bounded, so integration by parts
against \(x\varphi_t(x)\), with \(\varphi_t\) the density of \(tZ\),
gives
\[
 |\E[tZ e(tZ)]|\ll\int_{\R}|(x\varphi_t(x))'|\,dx
 =\E|1-Z^2|\le2 .
\]
Since \(\E A_t=0\) by symmetry and \(|e|\le1/2\), expansion
of \(\E(tZ+e(tZ))^2\) gives the claimed variance estimate.

\emph{The upper bound.}
For any integer law \(W\) of finite variance, adding an independent
uniform on a unit cell gives a density of entropy \(H(W)\) and
variance \(\Var W+1/12\). Gaussian maximality yields
\(N(W)\le 2\pi e(\Var W+1/12)\). Together with \(H(A_t)\ge h(tZ)\)
this proves \(N(A_t)=2\pi e t^2+O(1)\). Independence gives
\[
 N(A_t+A'_u)\le 2\pi e(t^2+u^2)+O(1).
\]
Subtracting \(N(A'_u)\ge 2\pi e u^2\) cancels the larger scale
and gives
\[
 N(A_t+A'_u)-N(A'_u)\le 2\pi e t^2+O(1)
 \qquad (u\ge t).
\]

\emph{The lower bound.}
Round the smaller summand first. Put \(v=t^2+u^2\) and set \(W=A_t+uZ'\). Denote by \(\gamma_v\)
the centered normal law of variance \(v\). Compare \(W\) with
\(tZ+uZ'\) while retaining \(Z\) in both experiments. Given \(Z\)
the two laws are Gaussian with common variance \(u^2\) and means
at distance at most \(1/2\). Forgetting \(Z\) gives
\[
 D(\cL(W)\Vert\gamma_v)
 \le \frac{\E e(tZ)^2}{2u^2}\le\frac{1}{8u^2}\le\frac{1}{4v},
\]
where the last inequality uses \(v\le2u^2\). Expanding the Gaussian log
density and using \(\E W^2=v+O(1)\) yields
\[
 h(W)=\tfrac12\log(2\pi e v)+\frac{\E W^2-v}{2v}
             -D(\cL(W)\Vert\gamma_v)
      =\tfrac12\log(2\pi e v)+O(v^{-1}).
\]
Rounding \(W\) gives exactly \(A_t+A'_u\). The conditional
differential entropy within a unit cell is at most zero, so
\(H(A_t+A'_u)\ge h(W)\). Exponentiating and using the upper
bound above gives \(N(A_t+A'_u)=2\pi e v+O(1)\). Subtract
\(N(A'_u)=2\pi e u^2+O(1)\) and divide by \(N(A_t)\ge2\pi e t^2\).
\end{proof}

Theorem~\ref{main} also gives a qualitative proof of sharpness.
Indeed \(H(A_t)\le H(A'_u)\) for \(t\le u\), since for every
\(k\) the \(k\) largest masses occupy the central \(k\) cells
and their sum decreases as the scale increases. Applying the theorem
to any sequence \(u=u(t)\ge t\) gives a lower bound of
\(2\pi e t^2-o(t^2)\) for the increment, which matches the upper
bound at leading order. The direct proof above gives the bounded
error without using Theorem~\ref{main}.

\paragraph{Why the conclusion concerns total variation.}
Even at equal scales, near equality need not control the variance. For example, replace
\(A_t\) by the mixture of its law with a point mass at
\(\lceil t^4\rceil\) of weight \(1/t\). For two independent
copies, conditioning on the two mixture indicators changes the
sum entropy by at most \(2h_{\rm bin}(1/t)=o(1)\), where \(h_{\rm bin}\) is binary entropy. The cases in
which a point mass was chosen have probability \(O(1/t)\), and
the conditional entropies are \(O(\log t)\). Thus both input and
sum entropies change by \(o(1)\), preserving near equality at
equal scales. Yet the variance is of order \(t^7\), while the
squared entropy scale is asymptotic to \(t^2\).

\section{Rearrangement on the integers}\label{sec:sorted}

We first treat the case of bounded entropy difference on the
integers. This section determines the masses in decreasing order.
Section~\ref{sec:locations} recovers their positions.

We start with two elementary estimates. For independent \(X,Y\) and a largest
atom of \(X\) of mass \(a\),
\begin{equation}\label{atom}
 H(X+Y)\ge H(X)+aH(Y)-h_{\rm bin}(a),
\end{equation}
where \(h_{\rm bin}\) is binary entropy. Condition on that atom, using
the entropy of the conditional \(X\) on the other branch. In particular
bounded growth over both diverging input entropies forces both largest
atoms to vanish.

For an integer law \(T\), or a law on a cycle of integral length,
let \(U,V\) be independent uniforms on \([-1/2,1/2)\),
independent of \(T\).
The histogram \(T+U\) has entropy \(H(T)\), using length measure also
on the cycle. Moreover
\begin{equation}\label{jitter}
 0\le h(T+U+V)-H(T)\le\tfrac12\TV(T,T+1).
\end{equation}
Indeed, up to translation the new density interpolates linearly
between adjacent masses. For weights \(1-t,t\) the gap of
\(\phi(x)=x\log x\) between two masses \(a,b\) is bounded by the gap
between \(a-\min(a,b)\) and \(b-\min(a,b)\). This follows by
differentiating in a common added offset and using concavity of
\(\log\). Integration over \(0<t<1\) bounds the gap by
\(|a-b|/4\). Sum over the edges. This argument also applies with
an unchanged discrete label and joint masses in each row.

\begin{lemma}\label{integer}
Let \(X,Y\) be independent with finite supports in \(\Z\) and diverging entropies
\(x,y\) with \(|x-y|=O(1)\). Then
\(H(X+Y)\ge F(x,y)-o(1)\). If \(H(X+Y)=F(x,y)+o(1)\),
the conclusion of Theorem~\ref{main} holds in \(\Z\).
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{integer}, first part]
It suffices to treat a subsequence with \(H(X+Y)\le F(x,y)+o(1)\).
Use the odd-level pairing of \cite[Section 3]{Wang}. More explicitly,
write the ordered masses of \(Y\) as \(q_1\ge q_2\ge\cdots\), padded by zeros.
Keep \(q_1\) unchanged and reduce \(q_{2j}\) to \(q_{2j+1}\) for \(j\ge1\).
This gives a mixture of \(Y_0,Y_1\) of weights \(1-r,r\), where
\(r=\sum_j(q_{2j}-q_{2j+1})\le q_1=o(1)\) by \eqref{atom}.
The first component has only odd nonempty strict superlevels. The
removed masses from index \(j\ge J\) sum to at most \(q_{2J}\le1/(2J)\).
Thus, when \(r>0\), the index of a removed atom under \(Y_1\) has
expected log at most \(O(\log(2/r))\), by integrating the tail
\(\min(1,O(e^{-t}/r))\). Comparing with probabilities proportional
to \(j^{-2}\) gives \(rH(Y_1)=o(1)\). Zero-weight components are
omitted. By the entropy inequalities for mixtures,
\[
 y_0=H(Y_0)\ge y-o(1),\qquad
 H(X+Y_0)\le H(X+Y)+o(1).
\]
For the latter use \(H(X+Y_1)\ge x\) and bounded growth over \(x\).

Rearrange both mass lists along \(0,1,-1,2,-2,\ldots\), giving
\(A,B\). The sum law of \(A+B\) majorizes that of \(X+Y_0\).
To see this for sets of sizes \(a\le b\), remove a chain along the
bottom and right edges of the ordered pair grid and iterate in the
remaining rectangle. Sums strictly increase along each chain. Thus
\(l\) sums catch at most \(\sum_{j=0}^{a-1}\min(l,a+b-1-2j)\) pairs.
For the two intervals in the indicated order, the second operand's
length is odd, so their sum profile is centered at zero or \(1/2\),
and the first \(l\) positions in that order attain the bound. The
chain argument is symmetric in the two sizes. Integrate over both
heights. In particular \(A+B\) is unimodal and its unit-shift
distance is its largest atom, which vanishes. Real entropy power
\cite[Theorem 1.3]{EGK} and \eqref{jitter} give
\begin{align*}
 F(x,y_0)&\le h(A+U+B+V)\le H(A+B)+o(1)\\
         &\le H(X+Y_0)+o(1)\le F(x,y)+o(1).
\end{align*}
This proves the lower estimate. Also \(y_0=y+o(1)\), since the
derivative in the second argument is bounded below on the indicated
range. All gaps in the display vanish.

\emph{The limiting shape of the two histograms.}
We use the transport argument of \cite[Section 3]{EGK}.
Scale the two histograms separately
by dividing by \(s_X,s_{Y_0}\). Both entropies become \(h(\gamma)\).
Their weighted sum with coefficients \(\sqrt\lambda,\sqrt{1-\lambda}\),
where \(\lambda=s_X^2/(s_X^2+s_{Y_0}^2)\), has entropy \(h(\gamma)+o(1)\).
The weights stay away from zero. Smooth each scaled density by a
sufficiently small independent Gaussian to change it in \(L^1\) and
all three entropies by \(o(1)\). For each fixed row this follows by
approximate identities on a bounded interval and a uniform Gaussian
tail outside a larger interval, since the initial densities are
bounded and compactly supported. The smoothing size can depend on
the row.

Let \(T_i\) be the increasing smooth transports from standard
Gaussians \(G_i\) to these marginals and \(L_i=\log T_i'(G_i)\).
The change of variables gives \(\E L_i=o(1)\), with integrability
from the finite absolute entropy integrals. Rotate independent standard
normals \(U_0,V_0\) by setting
\[
 G_1=\sqrt\lambda U_0+\sqrt{1-\lambda}V_0,\qquad
 G_2=\sqrt{1-\lambda}U_0-\sqrt\lambda V_0 .
\]
Condition on \(V_0\) and differentiate the weighted sum of the two
transported variables in \(U_0\). Its derivative is
\(\lambda e^{L_1}+(1-\lambda)e^{L_2}\). Consequently
\[
 \E[\log(\lambda e^{L_1-L_2}+1-\lambda)-\lambda(L_1-L_2)]=o(1).
\]
Indeed this nonnegative expectation is bounded by the entropy of the
weighted sum minus the weighted mean of the input entropies. The
integrand at \(t=L_1-L_2\) is at least \(c\min(t^2,|t|)\) uniformly
in these weights, by the second derivative on \([-1,1]\) and tangent
bounds beyond. Hence \(\E|L_1-L_2|\to0\), and independence and
conditional Jensen imply \(\E|L_i|\to0\).

Restrict each Gaussian source to \(|L_i|\le\eta\), of probability
\(q\to1\), with \(\eta\downarrow0\) sufficiently slowly. The symmetric
decreasing rearrangement of the conditional image density is bounded by
\(q^{-1}e^\eta\varphi(e^{-\eta}z)\), with \(\varphi\) the standard
normal density. Indeed a superlevel at height \(u\) comes from
\(\varphi>qu e^{-\eta}\), and transport expands its length by at
most \(e^\eta\) on this event. The envelope tends to \(\varphi\) in
\(L^1\) and its integral tends to one. Restore the discarded mass
and undo smoothing by the \(L^1\) contraction of rearrangement, which
follows by integrating symmetric differences of superlevels. Each
centered histogram differs from its symmetric rearrangement in
\(L^1\) by at most twice its largest atom, by the half-cell displacement
of each interval level. Thus both centered scaled histograms converge
in \(L^1\) to \(\varphi\).

\emph{The sorted masses of the sum.}
On the scale \(\sqrt{s_X^2+s_{Y_0}^2}\) the convolution
converges in \(L^1\) to \(\varphi\). Removing one of the two cell noises
does not change this limit, since
the \(L^1\) error is at most twice the unit-shift distance of the
unimodal sum. The sorted histogram of the original sum \(X+Y_0\)
has the same limit. For decreasing probability vectors
\(u\prec v\), summation by parts against \(\log u\) gives
\(H(u)-H(v)\ge D(v\Vert u)\). Indeed after truncating at the
last positive entry of \(u\), the difference between the two
sides is
\[
 \sum_{i}(v_i-u_i)\log u_i
 =\sum_{k<|\supp u|}\log(u_k/u_{k+1})\sum_{i\le k}(v_i-u_i)\ge0 .
\]
The support of \(v\) is contained in this initial segment by
majorization. Apply Pinsker to the vanishing rearrangement gap.
\end{proof}

\section{Recovering the integer locations}\label{sec:locations}
An interval of \(m\) integers added to another such interval
produces only \(2m-1\) sums. We show that at any two levels of
equal limiting length, about \(2m\) sums still account for almost
all the pairs. This is the point at which the positions of the
atoms enter the proof.

\begin{proof}[Completion of Lemma~\ref{integer}]
Use \(s=s_X\) as common unit and pass to a subsequence on which
\(s_{Y_0}/s\to c\in(0,\infty)\). The limiting sorted profiles have
standard deviations \(1,c,\sqrt{1+c^2}\). For every \(\ell>0\) choose
separate heights \(u,v\) in the two input profiles giving intervals
of length \(\ell\). The corresponding original level sets at heights
\(u/s,v/s\) have \((\ell+o(1))s\) points, by the \(L^1\) convergence
and the absence of plateaux in the limiting profiles.

Put \(k=\lfloor 2\ell s\rfloor\) and let \(C_k\) consist of the
\(k\) heaviest sums of \(X+Y_0\), padding by zeros if needed.
For \(a,b>0\) put \(E_a=\{x:s p_X(x)>a\}\) and
\(F_b=\{y:s p_{Y_0}(y)>b\}\). Write \(M_k(i,j)\) for the largest
number of pairs caught by \(k\) sums of two intervals of lengths
\(i,j\), and put
\[
 \Delta_k(a,b)=M_k(|E_a|,|F_b|)
      -\#\{(x,y)\in E_a\times F_b:x+y\in C_k\}\ge0 .
\]
For a law \(P\), write \(P^{[k]}\) for the sum of its \(k\)
largest masses. Since the same \(k\) positions attain all the
interval bounds in Section~\ref{sec:sorted}, integrating the two level indicators
gives
\[
 s^{-2}\int_0^\infty\!\int_0^\infty \Delta_k(a,b)\,da\,db
 =\cL(A+B)^{[k]}-\cL(X+Y_0)^{[k]}=o(1).
\]
The last step follows from the sorted sum convergence. At the
prescribed heights the difference is \(o(s^2)\). Indeed monotonicity
of level sets and continuity of the limiting lengths make the change
in either count at most \(o_\eta(1)s^2+o(s^2)\) within a rectangle of
fixed radii \(\eta\) about those heights. For the interval count use
nested intervals and bound changed pairs by the number of changed
sites times the other length. Averaging over the rectangle and then
sending \(\eta\) to zero proves the assertion. At these heights the
interval comparison misses only \(o(s^2)\) pairs.

Trim the larger of \(E_u,F_v\) to equal size \(m\sim\ell s\)
and keep the pairs adding into \(C_k\). The resulting
restricted sumset on a proportion \(1-\xi\) of pairs has size at
most \((2+o(1))m\), with \(\xi\to0\). Increase \(\xi\) if necessary
to at least \(4/m\). The hypotheses of Shao and Xu
\cite[Theorem 1.1]{SX} hold: \(m\ge2/\sqrt\xi\) and the upper
size is below \(((3+\sqrt5)/2-11\sqrt\xi)m\) eventually. Their
two progressions have the same step, miss at most \(\sqrt\xi m\)
points each, and have length at most the restricted sumset size
minus \((1-5\sqrt\xi)m\). Thus each original level differs in
\(o(s)\) sites from a progression of \((\ell+o(1))s\) sites.

\emph{Agreement of the steps.} Fix one reference length.
Any other fixed length can be joined to it
by a finite chain with successive ratios strictly between \(1/2\)
and two. By nesting, successive approximating progressions overlap
in more than half of each, with a margin of order \(s\). Their
positive steps must agree, since otherwise the intersection is in a
sublattice of index at least two in one progression. The cosets agree
as well. The two inputs thus have one step and possibly different
cosets. Letting the fixed lengths grow shows that each coset carries
\(1-o(1)\) mass. Indeed the complement of the level set has mass
tending to the Gaussian mass below the chosen height, and \(o(s)\)
exceptional sites have mass \(o(1)\) by the \(L^1\) convergence
of the sorted histograms.

\emph{Location of the centers.}
Read each coset in common step units, center it at a site nearest
its reference midpoint and divide indices by \(s\). The resulting
histograms, with cell length \(1/s\), are precompact in
\(L^1\). To see this, for a countable dense family of positive
lengths the approximating intervals have bounded endpoints in these
coordinates, by intersection with the reference interval. Extract
convergent endpoints diagonally. On any compact height interval
inside the range of the limiting profile, nesting and continuity
of its level lengths allow the layer integral to be approximated in
\(L^1\) by finite sums at these heights. The integrated tails at
small and large heights vanish uniformly in the limit by the sorted
\(L^1\) convergence, using \(\int\min(f,\eta)\) at the bottom and
\(\int(f-M)_+\) at the top. This proves the claimed compactness.
One can normalize the restricted laws now, since the omitted mass
tends to zero.

The two limits have the prescribed Gaussian rearrangements. Their
convolution also has the prescribed Gaussian rearrangement. Indeed
the discrete sum changes by \(o(1)\) in TV on restricting to the
cosets. The histogram of the reindexed sum differs from the
convolution of the reindexed histograms only by an extra cell jitter.
Its effect tends to zero because translations by at most one cell
of either converging input histogram cost \(o(1)\) in \(L^1\).
Reindexing individual masses preserves the decreasing rearrangement.
All three limit entropies are therefore exactly Gaussian at the
specified scales. Equality in the real entropy power inequality
\cite[Theorem 1.3]{EGK} forces Gaussian translates. Indeed,
divide the two limiting variables by \(1,c\), respectively.
They have entropy \(h(\gamma)\), as does their weighted sum
with coefficients \(1/\sqrt{1+c^2},c/\sqrt{1+c^2}\).
The equality case gives normals of common variance, which
their entropies fix at one. Rounding the centers to
index sites changes TV by \(o(1)\), and integrating over the cells
returns the desired rounded laws. Restoring \(Y\) in place of
\(Y_0\) costs at most \(r=o(1)\). This subsequence argument proves
the lemma.
\end{proof}

\section{From the integers to abelian groups}\label{sec:rectify}

We need an integer model that preserves both the individual
pair sums and the mixed sums. We first construct such a model
on finite sets of probability \(1-o(1)\). We then show that
near equality also preserves the two entropy scales when we
condition on these sets.

Let \(X,Y\) be independent and put \(M=\max(H(X),H(Y))\).
Suppose \(M\to\infty\),
\(\log q(G)-M\to\infty\), the entropy gap is bounded, and
\(H(X+Y)-M=O(1)\). Write \(A,B,C\) for the information contents
\(-\log p_X(X),-\log p_Y(Y),-\log p_{X+Y}(X+Y)\).
Then \(\E e^{A-C}\le1\) by first summing the output masses over
the support of \(X\) at fixed \(Y\). The same holds for \(B\).
Thus the negative parts of \(C-A,C-B\) have bounded expectations,
and so do the positive parts by the mean bounds. Independence of
\(A,B\) and conditional Jensen now give
\[
        \E(|A-M|+|B-M|+|C-M|)=O(1).
\]
Choose \(g\to\infty\) sufficiently slowly. Call an atom typical
if its information content lies in \([M-g,M+g]\). Each typical set has at most
\(e^{M+g}\) atoms, maximum mass at most \(e^{-M+g}\) and probability
\(1-o(1)\). Let \(T\) be the typical output set. Retain the typical
\(X\)-atoms with conditional probability at least \(7/8\) of producing
a sum in \(T\), and similarly on the other side. The retained sets
\(A_0,B_0\) have probability \(1-o(1)\) by Markov. Their conditional
entropies are \(M+O(1)\) by the absolute deviation bound.

For each difference \(a-a'\) in \(A_0-A_0\) choose a witnessing pair.
A positive absolute mass of typical \(Y\)-partners gives two sums in
\(T\), hence at least \(c e^{M-g}\) different ordered pairs of such
sums. They determine the difference. Thus
\(|A_0-A_0|\ll e^{M+3g}\), and likewise for \(B_0\).
For each \(a+b\) of the retained sets choose a witness. Independent
typical \(a',b'\) give
\((a+b',a'+b',a'+b)\in T^3\)
with probability bounded below by the union bound. There are at least
\(c e^{2M-2g}\) distinct such triples, each determining \(a+b\) by
alternating addition. Consequently for \(U=A_0\cup(-B_0)\),
\[
 c e^{M-g}\le |U|\le 2e^{M+g},\qquad |U-U|\ll e^{M+5g}.
\]
Pl\"unnecke's inequality applied with base \(-U\) and summand \(U\) gives doubling \(e^{O(g+1)}\).
Use Green--Ruzsa \cite[Theorem 1.1]{GR}, symmetrize the resulting
box about a translated origin, and apply Tao--Vu
\cite[Corollary 1.18]{TV} with dilation two. We obtain a translated
two-proper coset progression containing \(U\), of size at most
\(C(g)e^M\). Indeed the rank and enlargement factors depend only on
\(g\), and symmetrizing costs at most two per coordinate. Choose \(g\)
slowly enough that this size is less than \(q(G)\). Its finite period
subgroup is therefore trivial.

Read the coordinates of \(X\) relative to the box origin and the
negatives of the coordinates of \(-Y\) relative to that same origin.
The mixed sums are precisely coordinate differences. Two-properness
preserves and reflects their equalities, as well as the separate
pair tables. A generic integer linear form, avoiding the finite set of
hyperplanes of unwanted coincidences, embeds these lists in \(\Z\).
Thus the two conditional entropies and their mixed sum entropy are
preserved exactly.

\begin{prop}\label{absolute}
For independent \(X,Y\), if the smaller input entropy and
\(\log q(G)-M\) both tend to infinity then
\[
                   H(X+Y)\ge F(H(X),H(Y))-o(1).
\]
For bounded entropy gap, equality up to \(o(1)\) implies the two
Gaussian conclusions of Theorem~\ref{main}.
\end{prop}
\begin{proof}
Pass to subsequences on which the absolute entropy difference
either diverges or stays bounded. In the first case the lower
bound follows from monotonicity, since \(F=M+o(1)\). In the
second case it suffices to consider bounded growth.
Condition on the independent indicators of \(X\in A_0\) and
\(Y\in B_0\). When both variables are retained, apply
Lemma~\ref{integer} in the integer model. In the other three
cases use \(\max(x,y)\ge F(x,y)-\tfrac12\log2\) for the
conditional entropies \(x,y\). These cases have total probability
\(o(1)\). By conditioning and convexity we obtain
\[
 H(X+Y)\ge \E F(x,y)-o(1)
 \ge F(\E x,\E y)-o(1)=F(H(X),H(Y))-o(1).
\]
The last equality follows because conditioning reduces each
input entropy by the entropy of its indicator, which is \(o(1)\),
and both partial derivatives of \(F\) lie in \([0,1]\).

Under near equality, Lemma~\ref{integer} is sharp up to \(o(1)\)
on the retained pair and the Jensen gap tends to zero. To see
the effect on scales, write
\(F(x,y)=(x+y)/2+\varphi_0(x-y)\), with
\(\varphi_0(t)=\frac12\log(e^t+e^{-t})\).
At the bounded mean difference the tangent slope is bounded away
from \(\pm1/2\), so the gap above this tangent dominates
\(c|t|-C\). On the event where only \(X\) was discarded this
implies that its probability times the absolute difference of
the two branch entropies tends to zero. Since both retained
entropies are \(M+O(1)\), the probability of discarding \(X\) times
its own conditional entropy difference tends to zero. Explicitly,
if \(p\) is its discard probability and \(x_0,x_1\) the retained
and discarded entropies, then \(p|x_1-x_0|=o(1)\), and
\(H(X)-x_0=h_{\rm bin}(p)+p(x_1-x_0)=o(1)\).
The same argument gives the retained entropy \(H(Y)+o(1)\).

In the integer model use Lemma~\ref{integer}. For any fixed central
window of Gaussian indices with radius a constant times the scale,
the missing indices are \(o(\text{scale})\), since each Gaussian atom
there has mass bounded below by a constant times the reciprocal scale.
The map back to \(G\) is affine on the occupied indices.
Indeed on a window of length \(m\) with \(o(m)\) holes every shift
\(|j|\le m/10\) occurs. Its increment is well defined by pair
equalities. For \(j,l,j+l\) in this range, a translated triangle
exists since the boundary excludes at most \(m/5\) origins and the
holes at most \(3o(m)\). Thus increments add, hence are multiples of
the unit increment. Consecutive occupied indices are within this range.
The two unit increments in \(G\) coincide by comparing opposite
corners of a mixed sum using one adjacent pair on each side.
Injectivity makes the increment nonzero. Nested windows give the same
increments and origins. Letting their radii in scale units grow, then
restoring the discarded mass, proves the assertion. A relative
\(1+o(1)\) change in scale has \(o(1)\) TV cost by the same comparison
for real Gaussians.
\end{proof}

\section{Entropy growth from an approximate period}\label{sec:shift}

The \(o(1)\) error in Proposition~\ref{absolute} is sufficient
for one doubling. Over many doublings we need errors whose sum
still tends to zero. Lemma~\ref{period} bounds the error by two
quantities we can sum, the variation under one fixed shift and
a term depending on the order of that shift.

Write \(c_0=(\log2)/2\). We first prove an estimate on
\(\R/\Z\) with normalized length measure. For densities \(f_i\) with
\(D_i=\int f_i\log f_i\ge K\) finite, we claim
\begin{equation}\label{circle}
 h(f_1*f_2)-\tfrac12(h(f_1)+h(f_2))
                    \ge c_0-O(e^{-K/2}).
\end{equation}
By the circle rearrangement inequality \cite[Theorem 1]{CI} we may
assume symmetric decreasing inputs. Indeed, apply the set inequality
to both input superlevels and an arbitrary measurable output set
\(E\), then integrate in the two heights. Writing a star for
symmetric decreasing rearrangement gives
\[
 \int_E (f_1*f_2)\le\int_{E^*}(f_1^* * f_2^*) .
\]
Taking the supremum after subtracting \(a|E|\) bounds
\(\int(f_1*f_2-a)_+\) by the corresponding rearranged integral
at every \(a\ge0\). Convexity, by piecewise linear approximation
of \(x\log x\) from below, gives the entropy comparison. Put
\(B=[-1/4,1/4]\) on the circle. Clip each density at its boundary
height on \(B\), taking a separating height in case of a jump.
The clipped part has mass \(t_i\), and on normalizing gives a density
\(T_i\) with at least half its mass uniform on \(B\), since it equals
its maximum on \(B\). The excess gives a density \(A_i\) of weight
\(1-t_i\) supported on \(B\). Put \(L_i=D(A_i\Vert u_B)\).
Since \(T_i\le2\), convexity gives
\(D_i\le\log2+(1-t_i)L_i\). Take \(K>\log2\), omitting zero-weight
terms.

Since the sum of two points of \(B\) does not wrap except at
the endpoints, real entropy power gives an entropy gain of at
least \(c_0\) over the mean for \(A_1*A_2\). For \(i\ne j\),
\[
 h(A_i*T_j)\ge
 \max\{h(A_i)+L_i/2,h(T_j)\}
 \ge \tfrac12\bigl(h(A_i)+h(T_j)\bigr)+L_i/4 .
\]
Indeed at least half the mass of \(T_j\) is a uniform component
on \(B\), and \(h(A_i*u_B)\ge h(u_B)=h(A_i)+L_i\).
Concavity gives the first term in the maximum. The second follows
by conditioning on the first input. The gain for \(T_1*T_2\)
is nonnegative. Conditioning on the component labels in the output
and bounding the input mixing errors by the two binary entropies
gives the following lower bound for the left side of \eqref{circle}.
\[
 c_0(1-t_1)(1-t_2)+\tfrac14(t_1+t_2)(K-\log2)
            -\tfrac12\sum_i h_{\rm bin}(t_i).
\]
After discarding \(c_0t_1t_2\), use \(h_{\rm bin}(t)\le t\log(e/t)\).
With \(a=(K-\log2)/4-c_0\), each variable contributes at least
\[
 \inf_{t\ge0}\{at-\tfrac12 t\log(e/t)\}
       =-\tfrac12 e^{-2a}= -O(e^{-K/2}).
\]
This proves \eqref{circle}.

\begin{lemma}\label{period}
For independent copies \(T,T'\) and \(d\ne0\) of order \(m\), let
\(K=\log m-H(T)\) be sufficiently large. Then
\[
 H(T+T')-H(T)\ge c_0-\tfrac12\TV(T+T'+d,T+T')-C e^{-K/4}.
\]
The exponential term is zero at infinite order.
\end{lemma}
\begin{proof}
Condition on the occupied cosets of \(\langle d\rangle\), choosing
origins on each. Dither each index law with an independent unit cell,
using lines at infinite order and circles of length \(m\) otherwise.
Entropy on this disjoint union is the entropy of the coset label plus
mean conditional differential entropy. At infinite order real EPI gives
a gain over the mean of at least \(c_0\) for every pair of fibres.

At finite order let \(C\) denote the coset containing \(T\), and
put \(D(c)=\log m-H(T\mid C=c)\). Then
\(\E D(C)=K+H(C)\ge K\). Call a coset good if \(D(c)\ge K/2\).
Write \(D=D(C)\) and let \(\beta=\Pr(D<K/2)\). Two good fibres gain
\(c_0-O(e^{-K/4})\) by \eqref{circle} after rescaling. Every pair
gains at least \(|D-D'|/2\) by monotonicity. The contribution from
pairs with exactly one bad fibre is at least \(\beta K/2\), since
\((1-\beta)(\E[D\mid{\rm good}]-\E[D\mid{\rm bad}])\ge K/2\)
when \(\beta>0\). This covers the missing baseline on all pairs
involving a bad fibre for large \(K\).

Given a quotient sum, the dithered conditional sums are mixed with
their actual carry shifts. Concavity preserves the averaged lower
bound, and the quotient sum entropy is at least the input quotient
entropy. The result is the entropy of the histogram of \(T+T'\)
with a second unit jitter. Remove that jitter by \eqref{jitter} on
the labelled fibres, whose weighted shift discrepancy is exactly the
displayed TV distance.
\end{proof}

\section{A uniform estimate for iterated doubling}\label{sec:dyadic}

\begin{lemma}\label{dyadic}
Let \(S_j\) be the sum of \(j\) independent copies of \(Z_0\).
For nonnegative integers \(l\), possibly unbounded,
\begin{equation}\label{many}
 N(S_{2^l})\ge(1-o(1))2^lN(Z_0)
\end{equation}
when \(H(Z_0)\) and \(\log q(G)-H(Z_0)-lc_0\) both tend to infinity.
\end{lemma}
\begin{proof}

\emph{Propagation of a shift.}
For a fixed shift \(d\) with \(\TV(W+d,W)=\tau\le1/2\),
\[
 \TV(W_1+\cdots+W_j+d,W_1+\cdots+W_j)
                 \le\min(\tau,C/\sqrt j)
\]
for iid copies. For the second bound use the common part of the law
and its translate. Give the pair \((x,x+d)\) and its reverse each
mass \(\frac12\min(p(x),p(x+d))\), putting the residual on the
diagonal. Start one sum a step ahead. Use independent coupled pairs
until the offset walk first hits zero, then use identical samples.
The integer walk moves symmetrically with probability \(1-\tau\)
per step. Given \(s\) moves its survival from one is \(O((1+s)^{-1/2})\)
by the reflection principle and the central binomial bound. Averaging
over the binomial count proves the claim. If \(d\) has order two keep
the two orientations as auxiliary labels, and stop at integer offset
zero even if the group elements agreed earlier. The first bound follows
by contraction. Splitting at \(2^k=\tau^{-2}\) gives
\[
 \sum_{k\ge0}\min(\tau,C2^{-k/2})=O(\tau\log(e/\tau)),
\]
with both sides interpreted as zero at \(\tau=0\).

\emph{Finding a shift.}
Suppose \eqref{many} fails by a fixed factor. Monotonicity then keeps
every intermediate entropy a diverging distance below \(\log q(G)\).
By Proposition~\ref{absolute}, for each dyadic \(n<2^l\) the positive
part of \(c_0-H(S_{2n})+H(S_n)\) is uniformly \(o(1)\).
Let \(\epsilon\) be the largest of these positive parts. If it is
zero there is no loss. Otherwise skip the first
\(\min(l,\lfloor\epsilon^{-1/2}\rfloor)\) scales at total cost
at most \(\sqrt\epsilon\). A fixed loss requires at least one
further positive term. At the first
subsequent scale of positive loss, \(n\to\infty\) and
\(H(S_{2n})-H(S_n)<c_0\). Successive entropy increments decrease
since convolution degrades the observation of a fresh summand.
Therefore
\[
 I(Z_0;Z_0+S_{2n-1})=H(S_{2n})-H(S_{2n-1})\le c_0/n
\]
using independent variables. Pinsker and the triangle inequality for
two independent choices \(z,z'\) of that summand give
\(\E\TV(S_{2n}+z-z',S_{2n})^2\le2c_0/n\), first for \(S_{2n-1}\)
and then by contraction. If \(p\) is the maximal atom of \(Z_0\), the
chance of distinct choices is at least \(1-p\). For \(p>1/2\), repeating
the atom and using \eqref{atom} at \(S_n\) gives
\[
            p^n H(Z_0)\le c_0+\log2,
       \qquad 2n(1-p)\ge n\log(1/p)\longrightarrow\infty .
\]
For \(p\le1/2\) we already have \(n(1-p)\to\infty\).
Hence some nonzero \(d\) satisfies \(\TV(S_{2n}+d,S_{2n})=o(1)\).

\emph{Summing the errors.}
Apply Lemma~\ref{period} at every remaining doubling, including the
selected one, with this same \(d\). At the doubling from \(2^k n\)
to \(2^{k+1}n\) the shifted law is the sum of \(2^k\) independent
copies of \(S_{2n}\). Thus the shift errors are summable with total
\(o(1)\).
All these entropy increments are at least \(c_0/2\) eventually, since
even the smallest remaining margin diverges. Reading backwards, the
margins in the exponential errors therefore grow at least linearly
in the number of scales. More precisely, for \(L=2^l\) the total
exponential error is bounded by
\[
 C\exp\bigl(-(\log q(G)-H(S_L))/4\bigr)
       \sum_{j\ge0}e^{-jc_0/8}=o(1).
\]
The total positive loss is \(o(1)\), contradicting the assumed
fixed loss.
\end{proof}

We can now amplify a small entropy increment to a fixed size.
The number of copies needed may diverge, which is why uniformity
in Lemma~\ref{dyadic} matters.

\begin{prop}\label{relative}
Under the hypotheses of Proposition~\ref{absolute},
\[
 N(X+Y)\ge N(X)+N(Y)-o\bigl(\min\{N(X),N(Y)\}\bigr).
\]
\end{prop}
\begin{proof}
Order the inputs so that \(H(X)\le H(Y)\).
A failure by a fixed coefficient \(1-\eta\), \(0<\eta<1\), requires
\(r=N(X)/N(Y)\to0\) along a subsequence by the absolute result.
Choose a small fixed \(t>0\) and a dyadic \(m\) with \(t\le mr<2t\).
For \(B_m\) the sum of \(m\) copies of \(X\), data processing gives
\[
 H(Y+B_m)-H(Y)\le m[H(Y+X)-H(Y)]\le(1-\eta)mr/2.
\]
The target \(H(X)+\frac12\log m=H(Y)+\frac12\log(mr)\) has
the required margin below \(\log q(G)\), so
Lemma~\ref{dyadic} gives \(N(B_m)\ge(1-o(1))mN(X)\).
Both input entropies in \((Y,B_m)\) are at most \(H(Y)+O(1)\)
by the upper bound. The absolute lower estimate gives at least
\(\frac12\log(1+(1-o(1))mr)-o(1)\) for the same increment. Take
\(0<t<\eta/2\). For \(w=mr\in[t,2t)\) we have
\(\log(1+w)\ge w-w^2/2\ge(1-t)w\), leaving a fixed positive
gap over \((1-\eta)w\). This is a contradiction.
\end{proof}

\section{Recovering the step from two copies of the smaller summand}\label{sec:small}

Proposition~\ref{relative} proves the lower bound of
Theorem~\ref{main} with the stated input hypotheses. For the
inverse assertion, pass to a subsequence on which \(r=N(X)/N(Y)\)
has a limit. A positive limit gives a bounded entropy gap and
\(H(X+Y)=F(H(X),H(Y))+o(1)\), so Proposition~\ref{absolute}
applies. It remains to treat \(r\to0\), when
\[
             I(X;X+Y)=H(X+Y)-H(Y)=(1+o(1))r/2.
\]
Two copies of \(X\) already identify the step. Let \(X'\) be an
independent copy, also independent of \(Y\). By data processing,
\[
 H(Y+X+X')-H(Y)\le 2I(X;X+Y)=(1+o(1))r.
\]
Thus \(N(Y+X+X')\le N(Y)+(2+o(1))N(X)\). Both \(Y\) and
\(X+X'\) have entropy at most \(H(Y)+o(1)\), so the lower
bound of Proposition~\ref{relative} applies to them. If
\(N(X+X')\ge N(Y)\) along a subsequence, it gives at least
\((2-o(1))N(Y)\) for the output power, a contradiction. Hence
\[
 (1-o(1))N(X+X')\le N(Y+X+X')-N(Y)
                       \le (2+o(1))N(X).
\]
Applying the lower bound to \(X,X'\) gives the reverse estimate
at leading order. Thus \(H(X+X')=H(X)+\frac12\log2+o(1)\),
and Proposition~\ref{absolute} supplies \(d\ne0\) and an origin
for \(X\).

The next task is to use this step to locate \(Y\). The approximation
of \(X\) just obtained has error \(o(1)\), whereas the information
we must estimate is of order \(r\). We therefore condition on a
part of \(X\) that agrees exactly with a portion of a Gaussian law.

Put \(\tau=s_X,\ \sigma=s_Y\), so \(\tau/\sigma=\sqrt r\).
After translation, take the pointwise minimum of the small law on
\(\langle d\rangle\) and the sampled Gaussian
\[
          g_\tau(j)=e^{-j^2/(2\tau^2)}
                        \bigg/\sum_{l\in\Z}e^{-l^2/(2\tau^2)}
\]
on the integer indices, using one centered period if \(d\) has finite
order. Its mass \(\alpha\) tends to one by Riemann sums, since the
sampled and rounded laws are \(o(1)\) apart and the period divided by
\(\tau\) tends to infinity. Normalize this overlap as a random index
\(Q\). Domination by \(g_\tau/\alpha\) gives
\[
 Q/\tau\Rightarrow\gamma,\quad \E(Q/\tau)^2\to1,\qquad
 H(Q)-\log\tau\to h(\gamma).
\]
The last assertion follows by expanding the divergence to \(g_\tau\),
which is at most \(-\log\alpha\). Let \(J\) mark selection of the
overlap component, so that \(\Pr(J=1)=\alpha\) and \(X\) given
\(J=1\) has law \(Qd\). Choose the mixture independently of \(Y\).
Since \(J,X,Y+X\) form a Markov chain,
\[
 I(X;Y+X)=I(J;Y+X)+I(X;Y+X\mid J)\ge\alpha I(Q;Y+Qd).
\]
Here \(j\mapsto jd\) is injective on the chosen indices. Hence
\begin{equation}\label{signal}
                  I(Q;Y+Qd)\le (1+o(1))r/2.
\end{equation}
The information bound loses a factor \(1/\alpha=1+o(1)\).
An additive error of order \(1-\alpha\) could have exceeded \(r\).

\section{Smoothing the larger summand along the common step}

We will smooth the law of \(Y\) enough to obtain compactness
on bounded intervals while increasing its entropy by arbitrarily
little. The same information bound \eqref{signal} gives both
estimates.

Work on the disjoint union of the occupied cosets of \(\langle d\rangle\),
choosing an index origin on each. Thicken each index space to a real
line or a circle of circumference \(\operatorname{ord}(d)\). Addition
of an index preserves the coset label. Use counting measure on the
labels and length measure within each component. In these coordinates
\(Y+j\) denotes the translate \(Y+jd\) in \(G\).

Fix \(0<\eta<1/4\). Take two intervals of positive limiting probability
for \(Q/\tau\), for instance \([0,\eta/4]\) and
\([\eta/2,3\eta/4]\). Conditional Pinsker in \eqref{signal} gives an
integer \(l\) with
\[
             \eta\tau/4\le l\le\eta\tau,\qquad
                 \TV(Y+l,Y)=O_\eta(\sqrt r).
\]
Indeed in each interval choose an index whose translate is within
\(O_\eta(\sqrt r)\) of the common output law, and subtract.
More explicitly, if \(P\) is the law of \(Y+Qd\), then
\[
 \sum_j\Pr(Q=j)\,\TV(Y+jd,P)^2
 \le \tfrac12 I(Q;Y+Qd)\le(1+o(1))r/4 .
\]

Let \(U\) be independent uniform noise on the centered segment of
length \(l\), and \(V\) an independent unit cell. Scale the indices
of \(Y+U+V\) by dividing by \(\sigma\), obtaining a density \(p_n\)
in row \(n\). A finite circumference becomes
\(\operatorname{ord}(d)/\sigma\ge q(G)/\sigma\to\infty\),
directly by the hypothesis on \(H(Y)\). The sum of
the variations of these densities is \(O_\eta(1)\). Differentiating
the uniform segment gives the difference of two shifted histograms
divided by \(l/\sigma\), bounded in \(L^1\) by the displayed TV
estimate times \(2\sigma/l\). In particular the densities are bounded
above by a constant \(M_\eta\), adding the mean density on a circle
when necessary.

We need an entropy estimate uniform in the tail of \(Y\). The identity
\(Y+U=(Y+Q)-(Q-U)\) and data processing give
\[
 h(Y+U)-H(Y)\le H(Y+Q)-H(Y)+h(Q-U)-H(Q).
\]
Indeed \(I(Y;Y+U)=h(Y+U)-h(U)\),
\(I(Y;Y+Q)=H(Y+Q)-H(Q)\), and the additional conditional information
from \(Q-U\) costs at most \(h(Q-U)-h(U)\) because \(Y,Y+Q\)
determine \(Q\). These identities include all coset labels. Adding
\(V\) costs at most \(h(U+V)-h(U)\le\log(1+1/l)\) by data processing.
Here \(V\to U+V\to Y+U+V\) is a Markov chain, and the support
of \(U+V\) has length at most \(l+1\).
Before wrapping, the variance bound for Gaussian entropy gives
\[
 h(Q-U)\le \log\tau+h(\gamma)
                  +\tfrac12\log(1+\eta^2/12)+o(1).
\]
Wrapping subtracts the conditional entropy of the wrap index, so
the bound still holds on a circle. With \eqref{signal} this proves
\begin{equation}\label{smooth}
 0\le h(Y+V+U)-H(Y)=h(p_n)-h(\gamma)\le C\eta^2+o(1).
\end{equation}
All hybrid entropies used here exist: a mixture of translates of a
bounded uniform density with a finite-entropy discrete index has
entropy between the entropy of the density and that entropy plus the
index entropy.

\section{Separated profiles and their Fisher information}

The smoothed densities may spread over several cosets, or over
regions moving apart within one coset. We separate these regions
and show that their limiting densities share a single bound on
Fisher information.

\begin{lemma}\label{compact}
Suppose
densities \(p_n\) on countably many disjoint lines, or on disjoint circles
with common length tending to infinity, have uniformly bounded total
variation as functions, supremum at most \(M\ge1\), and entropy
bounded above. On a subsequence one obtains profiles \(f_j\) on
\(\R\) of positive masses \(\alpha_j\) by local \(L^1\) convergence
about centers in the components. Distinct centers are on different
components or diverge in their intrinsic distance. Moreover
\begin{equation}\label{profiles}
 \sum_j\alpha_j=1,\qquad
 \liminf h(p_n)\ge H((\alpha_j)_j)+\sum_j\alpha_j h(g_j),
                       \qquad g_j=f_j/\alpha_j .
\end{equation}
\end{lemma}
\begin{proof}
The mass on \(0<p_n<a<1\) is at most
\((h(p_n)+\log M)/\log(1/a)\). By the one-dimensional variation
formula, integrating the perimeters of superlevel sets over their
heights gives total variation. In one dimension these perimeters
count the endpoints after modification on null sets. One can see
the bound needed here by taking nested finite partitions of each
component at a dense set of Lebesgue points. The integral of the
count of successive crossings equals the sum of absolute changes
on the partition. Refine and exhaust the components. The crossing
counts increase, and at almost every height a finite count gives
a union of intervals up to null sets. Some
threshold between \(a/2\) and \(a\) therefore gives \(O(1/a)\)
intervals of total length at most \(2/a\). A full circle at this
level is impossible eventually. Thus for each fixed error finitely
many intervals of bounded length cover all but that error. Take
successive errors \(2^{-j}\), extracting so that all pairs of centers
are at bounded or diverging distances, using infinite distance for
different components. Keep one center per bounded-distance class.
Local compactness follows on each bounded window by approximating
by cell averages with \(L^1\) error at most mesh times variation.
Diagonal extraction gives the limits. Discard limits of mass zero.
Disjoint windows bound total profile mass by one. Conversely for
each fixed error the associated covering intervals all lie within
a fixed radius of finitely many representative centers, since
both their lengths and their distances to those centers are bounded.
Local convergence in these windows gives total profile mass at
least one minus that error.
The entropy integrals on each bounded window converge by continuity
of \(x\log x\) on \([0,M]\). The remaining entropy is at least
minus the remaining mass times \(\log M\). Equivalently apply
monotone convergence to \(f\log(M/f)\) on growing windows. This
gives the bound by \(\sum_j-\int f_j\log f_j\). The split into mass entropy
and normalized entropies is legitimate even before the Fisher
estimate. Write \(b_j=\|f_j\|_\infty\). On any finite collection
of fixed windows, lower semicontinuity of variation bounds the
sum of the limiting variations by the original uniform bound.
Exhausting the lines and then the collection shows that
\(2\sum_j b_j\le\sum_j\operatorname{Var}_{\mathrm{BV}}(f_j)<\infty\),
since an integrable function of bounded variation on the line
has limit zero at both ends. Consequently
\[
  \sum_j\alpha_j\int g_j\log^+g_j
    \le \sum_j\alpha_j\log^+(b_j/\alpha_j)
    \le \sum_j b_j<\infty .
\]
Thus expanding each profile entropy produces no cancellation
of infinite terms.
\end{proof}

Apply Lemma~\ref{compact} at fixed \(\eta\) to the densities in
\eqref{smooth}. Write \(\mathcal I(g)\) for Fisher information on
the line, using its dual formula
\[
 \mathcal I(g)=\sup_{\phi\in C_c^\infty(\R)}
                 \left(2\int\phi' g-\int\phi^2g\right).
\]
If finite, scaling the tests gives a bounded functional
\(\phi\mapsto\int\phi'g\) on \(L^2(g)\). For its representing
vector \(b\) we have
\[
 \int\phi'g=\int\phi b g,\qquad
 \int b^2g=\mathcal I(g),\qquad g'=-bg
 \quad\text{in distributions}.
\]
The norm identity follows by density of smooth compactly supported
tests in \(L^2(g)\). Thus \(\int|g'|\le\sqrt{\mathcal I(g)}\),
including when \(g\) vanishes on a set of positive measure.

\begin{lemma}\label{fisher}
The profiles of the smoothed laws obey
\(\sum_j\alpha_j\mathcal I(g_j)\le1\).
\end{lemma}
\begin{proof}
Let \(V_n\) have density \(p_n\), independent of \(Q\), and put
\(Z_n=V_n+Q/\sigma\). By \eqref{signal} and data processing,
\(I(Q;Z_n)\le(1+o(1))r/2\). Translate finitely many compact smooth
tests \(\phi_j\) to the corresponding centers and sum them to form
\(\phi_n\), using periodic tests on circles. Their supports are
eventually disjoint. The first two derivatives and the functions
themselves are uniformly bounded. Write \(T=Q/\tau\) and let
\(a(T)\) be its clipping at a fixed height, centered under its
actual law. For \(B_n=\sqrt r\,a(T)\phi_n(Z_n)\), the variational
inequality for relative entropy reads
\[
 \E_{\rm joint} B_n-\log\E_{\rm product}e^{B_n}
 \le I(Q;Z_n)\le(1+o(1))r/2 ,
\]
where the product uses the true marginals of \(Q,Z_n\).
Taylor expansion at \(V_n\) gives the joint mean
\[
 r\,\E[a(T)T]\sum_j\int\phi_j'f_j+o(r).
\]
The constant term vanishes by centering, and the remainder is
\(O(r^{3/2}\E T^2)\) for the fixed clipping. Under the product law
the log moment generating function at one is
\[
 \frac r2\,\E[a(T)^2]\sum_j\int\phi_j^2 f_j+o(r).
\]
Here the translated observation changes the second moment of the
bounded test by \(o(1)\), since \(\sqrt r\,T\to0\) in probability.
These expansions hold on the actual circles without unwrapping,
by periodicity. Divide the variational bound by \(r/2\), take the
limit, and then increase the clipping height. Both coefficients
\(\E[a(T)T]\) and \(\E[a(T)^2]\) tend in these successive limits to
one by the Gaussian limit and uniform integrability. We obtain
\[
 \sum_j\alpha_j\left(2\int\phi_j'g_j-\int\phi_j^2g_j\right)\le1
\]
for every finite family of tests. Optimize them independently
and exhaust the profiles.
\end{proof}

\section{Why one Gaussian profile carries almost all the mass}\label{sec:return}

By \eqref{profiles}, splitting the mass among several profiles
adds \(H((\alpha_j)_j)\) to the mean of their entropies.
We show that this mean is already at least \(h(\gamma)\).
Since smoothing added only \(O(\eta^2)+o(1)\) to the entropy,
little mass can remain outside the largest profile.

\subsection{The entropy--Fisher inequality without moment assumptions}
For a probability density \(g\) on the line with finite Fisher
information,
\begin{equation}\label{stam}
             h(g)\ge h(\gamma)-\tfrac12\log\mathcal I(g).
\end{equation}
Take its absolutely continuous representative and write
\(T=\Phi^{-1}\circ G\), where \(G,\Phi\) are the distribution
functions of \(g,\gamma\). Then \(T\) sends \(g\) to \(\gamma\),
and \(T'=g/\varphi(T)\) wherever \(g>0\). Clip \(T\) at \(\pm R\)
and integrate by parts against \(g\). The boundary terms vanish
because \(g\) tends to zero at both ends. Passing to the limit by
monotone convergence on the derivative and Cauchy--Schwarz on the
score gives
\[
 \int T'g=-\int T g'\le \sqrt{\mathcal I(g)} .
\]
Since \(T\) sends \(g\) to \(\gamma\), Jensen gives
\[
 h(\gamma)-h(g)=\int g\log T'
 \le \log\int g T'\le \tfrac12\log\mathcal I(g).
\]
The positive part of \(\log T'\) is integrable against \(g\)
by the preceding bound on \(\int g T'\). Thus the calculation
allows \(h(g)=+\infty\). Equality makes \(T'\) constant \(g\)-almost
everywhere. On each component where \(g>0\), \(T\) is therefore
affine with that positive slope and \(g=T'\varphi(T)\). Such a
component has no finite endpoint by continuity of \(g\). Thus the
only equality densities are Gaussian. Also \(\|g\|_\infty\le
\sqrt{\mathcal I(g)}\), so the negative entropy parts in
\eqref{profiles} are summable with weights \(\alpha_j\) under
Lemma~\ref{fisher}.

\subsection{Concentration in one profile}
By \eqref{stam}, Jensen's inequality and Lemma~\ref{fisher},
\[
       \sum_j\alpha_j h(g_j)
       \ge h(\gamma)-\tfrac12\log\sum_j\alpha_j\mathcal I(g_j)
       \ge h(\gamma).
\]
Consequently \eqref{smooth} and \eqref{profiles} give
\(H((\alpha_j))\le C\eta^2\). There is one profile of mass
\(\alpha\ge e^{-C\eta^2}\). Its normalized density \(g\) satisfies
\(\mathcal I(g)\le1/\alpha\) and \(h(g)\le h(\gamma)+o_\eta(1)\).
Indeed the other mass \(b=1-\alpha\) contributes at least
\(b h(\gamma)+(b/2)\log b\) by the same Jensen argument.

Such normalized profiles approach a unit Gaussian up to translation
as \(\eta\downarrow0\). To prove this take any sequence with
\(\limsup\mathcal I(g)\le1\) and \(\limsup h(g)\le h(\gamma)\).
Their variations and supremum norms are bounded. Apply
Lemma~\ref{compact} again on the line. The dual formula on finitely many
disjoint translated windows bounds the sum of the weighted profile
informations by one. The entropy comparison forces the entropy of
the profile masses to vanish. There is a single profile of mass one,
attaining equality in \eqref{stam} with Fisher information one.
Local \(L^1\) convergence and mass one give global convergence after
translation. This proves the assertion by subsequences.

\subsection{Returning to the discrete law on the group}
For fixed small \(\eta\), let \(w_n\) be the density of a unit
Gaussian placed in the component of the dominant profile with
the fitted translation, wrapped if necessary. If \(w\) is that
Gaussian in the limiting coordinates, then along the extracted
subsequence
\[
 \limsup_n\TV(p_n,w_n)
 \le 1-\alpha+\alpha\TV(g,w)=o_\eta(1).
\]
Indeed on any fixed window in those coordinates the overlap
integral tends to the integral there of \(\min(\alpha g,w)\).
Exhaust the line and use \(\min(\alpha g,w)\ge\alpha\min(g,w)\).
Finally the left side in \eqref{smooth} is
\(I(U;Y+V+U)\). Pinsker and averaging give a shift in the support
of \(U\) for which the shifted histogram \(Y+V\) is within
\(O(\eta)+o(1)\) of the smoothed law. Undo that shift in the fitted
center. Integrating over the original unit cells recovers \(Y\) and
the rounded Gaussian. Moving the center to the nearest integer costs
\(O(1/\sigma)\) in TV. A subsequence with a fixed positive error is
therefore impossible by choosing \(\eta\) small first. This proves
Theorem~\ref{main}, with exactly the step recovered from \(X\).

\section{Entropy power for blocks of summands}

\subsection{Repeated copies of the smaller summand}
Return to the unequal-scale case of Theorem~\ref{main}, with
\(r=N(X)/N(Y)\to0\) and \(N(X+Y)-N(Y)\sim N(X)\).
In Section~\ref{sec:small} we used just two copies of \(X\)
to identify its step. The argument also determines the entropy
power of a growing sum of copies of \(X\) as long as their
combined input power is \(o(N(Y))\).

Let \(m\to\infty\) be even with \(mr\to0\), and let \(B_m\)
be a sum of \(m\) independent copies of \(X\), independent also
of \(Y\). Decreasing increments give
\[
 H(Y+B_m)-H(Y)\le (1+o(1))mr/2,
 \quad N(Y+B_m)\le N(Y)+(1+o(1))mN(X).
\]
Every nonempty partial sum has entropy between \(H(X)\) and the
entropy of \(Y+B_m\). All uses of Proposition~\ref{relative} below
are therefore uniform. Applying it first to \(Y,B_m\) shows
\(N(B_m)<N(Y)\) eventually and then \(N(B_m)\le(1+o(1))mN(X)\).
Group the \(m\) copies into pairs. Each additional pair contributes at
least \((1-o(1))N(X+X')\) in power, since the partial sum already
has at least the entropy of a pair. It follows that
\[
 N(B_m)\ge(1-o(1))(m/2)N(X+X')=(1-o(1))mN(X).
\]
Thus \(N(B_m)=(1+o(1))mN(X)\). For odd \(m\to\infty\), the
adjacent even block sizes give the same conclusion by monotonicity.

\subsection{Disjoint blocks of comparable power}

Now the input laws may differ. We first allow an error \(o(P)\)
in the power of the full sum. This suffices to identify any two
blocks that each contribute a fixed fraction of \(P\).
In Section~\ref{sec:common} we use the finer error \(o(B)\)
to identify one step across different choices of blocks.

\begin{cor}\label{array}
Use the notation of Theorem~\ref{common}.
Suppose \(\min_i H(X_i)\to\infty\) and
\(\log q(G)-\tfrac12\log P\to\infty\). Then
\[
                       N(S)\ge(1-o(1))P .
\]
If \(N(S)/P\to1\), then \(N(S_J)=P_J+o(P)\) uniformly over all
nonempty subsets of indices. For every choice of disjoint \(J,K\)
with both \(P_J,P_K\ge cP\) for fixed \(c>0\), the laws of
\(S_J,S_K\) approach rounded Gaussians in total variation on
translates of a common cyclic direction, with respective scales
\(\sqrt{P_J/(2\pi e)},\sqrt{P_K/(2\pi e)}\).
\end{cor}
\begin{proof}
For the lower bound it suffices to treat the rows with \(N(S)\le2P\).
Every partial sum has entropy between the minimum input entropy
and \(H(S)\) by independence. Proposition~\ref{relative} therefore
applies simultaneously to all pairs of disjoint nonempty partial
sums with one error \(\eta=o(1)\). Otherwise one could select
a violating pair along a subsequence. In any order, adding one
summand costs at most \(\eta N(X_i)\) in the power inequality,
since the smaller power is no larger than this one. This proves
the lower bound. Near equality, sum first over \(J\), then add its
complement one variable at a time. This gives
\[
 (1-\eta)P_J\le N(S_J)\le N(S)-(1-\eta)(P-P_J).
\]
Apply this to \(J,K,J\cup K\). The power error for the two block
sums is \(o(P)\) and their smaller power is at least \((c-o(1))P\).
Theorem~\ref{main} gives the stated conclusion. Replacing the scales
by asymptotically equal ones costs \(o(1)\) in variation, first
for real normal densities by rescaling and then by data processing.
\end{proof}

\section{Proof of the common-step theorem}\label{sec:common}

We now prove Theorem~\ref{common}. The partition estimate will
control the entropy powers. To compare the steps obtained from
different partitions, we first show that the full sum determines
its step up to sign.

\begin{lemma}\label{step}
Suppose \(s\to\infty\), \(q(G)/s\to\infty\) and \(d,d'\ne0\).
If
\(\TV(\Gamma(a,d,s),\Gamma(a',d',s))\to0\),
then \(d'=\pm d\) eventually. Also, for \(s,t\to\infty\),
\[
 \TV\bigl(\Gamma(a,d,s)*\Gamma(b,d,t),
          \Gamma(a+b,d,\sqrt{s^2+t^2})\bigr)\longrightarrow0
\]
uniformly in the group and the translations.
\end{lemma}
\begin{proof}
For the first assertion keep only the indices
\(|j|\le Ls\) in each law, where \(L\to\infty\) slowly enough
that \(4Ls<q(G)\). This loses \(o(1)\) total mass and gives
injective parametrizations. Set \(m=\lfloor s\rfloor\).
Except for \(o(s)\) indices \(j\in[-m,m]\), there is a matching
index \(k(j)\) with
\[
       a+jd=a'+k(j)d',\qquad |k(j)|\le 3s/2 .
\]
Indeed a missing match costs at least
\((\varphi(1)-\varphi(3/2)+o(1))/s\) in the positive part of
the difference of the truncated laws, by integrating the normal
density on the two unit cells. The total positive part is \(o(1)\).

On the matched indices every difference of \(k\)-values is
determined by the difference of the indices, since two candidate
differences differ by at most \(6s<\operatorname{ord}(d')\).
Every shift of magnitude at most \(m/2\) occurs. Whenever
\(i,j,i+j\) are in this range, a translate of
\(\{0,i,i+j\}\) avoids the \(o(s)\) holes inside the interval,
since at least \(m\) starting sites are available before removing
holes. Hence the increments add, and consecutive matched sites
are separated by at most \(m/2\). It follows that
\(k(j)=k_0+bj\) there for some nonzero integer \(b\).
The domain has diameter \(2s-o(s)\) and the image has diameter
at most \(3s\), so \(|b|=1\). Adjacent matched sites give \(d=bd'\).

For the convolution assertion take independent standard normals
\(Z,Z'\). Conditional on \(Z\), replacing \(sZ\) by its nearest
integer in \(sZ+tZ'\) costs \(O(1/t)\) in variation, by integrating
the absolute derivative of the normal density of scale \(t\).
Round the sum and apply the map \(j\mapsto a+b+jd\).
Neither operation increases the distance.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{common}]
\emph{The total error over a partition.}
It suffices to work on rows with \(N(S)\le2P\).
As in Corollary~\ref{array}, there is one \(\epsilon=o(1)\)
such that, writing \(V_J=N(S_J)\), we have
\begin{equation}\label{charge}
 V_{J\cup K}\ge V_J+V_K-\epsilon\min(V_J,V_K)
\end{equation}
for all disjoint nonempty \(J,K\). Starting a sum with a largest
input in it gives
\[
 V_J\ge P_J-\epsilon\bigl(P_J-\max_{i\in J}p_i\bigr).
\]
This proves the lower bound. Assume henceforth \(V_I=P+o(B)\).
For every partition \(\mathcal P\) of the row we claim that
\begin{equation}\label{partitionerror}
                 \sum_{J\in\mathcal P}|V_J-P_J|=o(B)
\end{equation}
uniformly. The negative parts sum to at most \(\epsilon B\).
Let \(J_0\) contain a largest input. Add the other blocks to
\(J_0\) one by one. Then
\[
 V_I\ge V_{J_0}+(1-\epsilon)
              \sum_{J\in\mathcal P\setminus\{J_0\}}V_J .
\]
Since \(V_{J_0}\ge P_{J_0}-\epsilon B\) and \(P-P_{J_0}\le B\),
the sum on the right excluding \(J_0\) is \(O(B)\).
Thus \(\sum_{J\in\mathcal P}V_J\le V_I+o(B)\), which proves
\eqref{partitionerror}. In particular \(V_J=P_J+o(B)\)
uniformly in nonempty \(J\).

\emph{The step of the full sum.}
Split the row into two blocks by always placing the next input
in the block of smaller current sum of the \(p_i\). The final difference
between the two powers is at most \(\max_i p_i\), so each block
has power at least \(B/2\). By \eqref{partitionerror} the power
defect of this pair is \(o(B)\). Theorem~\ref{main} gives a common
step \(d\) for the two blocks. Their fitted scales may be replaced
by \(s(J)\) for the respective blocks, since their ratios to these
scales tend to one. The convolution assertion of Lemma~\ref{step}
now gives \(D_d(I)=o(1)\). Because \(q(G)/s(I)\to\infty\),
the first assertion of that lemma fixes \(d\) up to sign.

Consider any sequence of blocks with \(P_J\ge cB\). Pass to
subsequences on which the complementary power divided by \(B\)
has a limit in \([0,\infty]\). If the limit is positive, repeat
the two-block argument. It gives the same step up to sign by
comparison on the full sum. If \(P_{I\setminus J}=o(B)\), then
\[
 H(S)-H(S_J)=\tfrac12\log(V_I/V_J)=o(1).
\]
This is the mutual information between the complementary sum
and \(S\). Conditional Pinsker gives a translate of \(S_J\)
within \(o(1)\) of \(S\) in variation. Since \(s(J)/s(I)\to1\),
this case also gives \(D_d(J)=o(1)\). The same argument applies
to a sequence attaining the largest error, proving
\eqref{largeblocks}.

\emph{Small blocks and one exceptional set.}
Fix \(\delta>0\). Call a nonempty \(J\) bad if
\(\Delta_d(J)>\delta\). By \eqref{largeblocks}
the largest bad block has power \(o(B)\). We show that every
disjoint family of bad blocks has total power \(o(B)\).

Otherwise some such family has total power at least \(cB\)
along a subsequence. Choose \(0<\theta<\min(c,1/4)\) and stop
adding blocks of the family as soon as the total reaches
\(\theta B\). The selected blocks \(J_1,\ldots,J_k\) have total
power \((\theta+o(1))B\). Start with their complement \(A_0\)
and put \(A_j=A_{j-1}\cup J_j\). Every \(P_{A_j}\) is at least
\(P/2\), so all these partial sums already have the step \(d\).
Put
\[
                 e_j=V_{A_j}-V_{A_{j-1}}-V_{J_j}.
\]
The sum of the \(e_j\) is \(o(B)\) by telescoping and
\eqref{partitionerror} for the partition \(A_0,J_1,\ldots,J_k\).
Their negative parts sum to at most
\(\epsilon\sum_j V_{J_j}=o(B)\) by \eqref{charge}. Hence
\[
              \sum_{j=1}^k\bigl(|e_j|+|V_{J_j}-P_{J_j}|\bigr)=o(B).
\]
Dividing by the total selected power gives an index \(j\) with
\(|e_j|+|V_{J_j}-P_{J_j}|=o(P_{J_j})\).
Now \(V_{J_j}\sim P_{J_j}=o(B)\), while \(V_{A_{j-1}}\gg P\).
Apply Theorem~\ref{main} to \(S_{J_j},S_{A_{j-1}}\). Its step
must agree up to sign with \(d\) by Lemma~\ref{step} applied to
the large partial sum, after replacing its scale by \(s(A_{j-1})\).
Thus \(D_d(J_j)=o(1)\). Together with \(V_{J_j}/P_{J_j}\to1\)
this contradicts \(\Delta_d(J_j)>\delta\).

Take a maximal disjoint family of bad blocks and let \(E\) be
its union. Its power is \(o(B)\), and a bad block in the remaining
indices would enlarge the family. For \(\delta=1,1/2,1/3,\ldots\)
choose successive row cutoffs beyond which this union has power
at most \(\delta B\). Letting \(\delta\) decrease along the cutoffs
proves \eqref{allblocks}.
\end{proof}

\subsection{Which inputs can be omitted?}
One cannot in general take \(E=\varnothing\). On the integers,
take two independent copies of \(A_t\) from Section~\ref{sec:sharp} and an
independent uniform law on an interval of length
\(m=\lfloor\sqrt t\rfloor\). Then \(P=4\pi e t^2+O(t)\) and
\(B\sim2\pi e t^2\). The sum has variance \(2t^2+O(t)\), so
the unit-cell entropy bound gives \(N(S)\le P+O(t)\).
Theorem~\ref{common} gives the reverse estimate up to \(o(B)\).
Yet the uniform input stays a fixed distance from every fitted
rounded Gaussian by the interval calculation in Section~\ref{sec:scale}.

The same example suggests measuring the total power of the inputs
with small entropy. If this power is negligible at each fixed
cutoff, the minimum entropy need not diverge.

\begin{cor}\label{weightedinputs}
All conclusions of Theorem~\ref{common} hold if the condition on
the minimum entropy is replaced by
\[
        \sum_{i:\,H(X_i)\le L}p_i=o(B)
                 \qquad\text{for every fixed }L<\infty .
\]
\end{cor}
\begin{proof}
Choose \(L\to\infty\) sufficiently slowly that the indicated set
\(F\) still satisfies \(P_F=o(B)\). Put \(R=I\setminus F\).
There are at least two retained indices eventually, since otherwise
\(P_F\ge B\). A largest input belongs to \(R\), so
\(B_R=P_R-\max_{i\in R}p_i=B-P_F\sim B\).
By monotonicity and the lower bound
for \(R\),
\[
             N(S)\ge N(S_R)\ge P_R-o(B_R)=P-o(B).
\]
Near equality gives \(N(S_R)=P_R+o(B_R)\). Apply the theorem to
\(R\) and adjoin \(F\) to its exceptional set. This proves
\eqref{allblocks}.

To recover \eqref{largeblocks} even for blocks meeting \(F\), let
\(P_J\ge cB\) and \(K=J\cap R\). Then \(P_K/P_J\to1\) uniformly.
The theorem on \(R\) gives \(N(S_K)\sim P_K\) and \(D_d(K)=o(1)\).
If \(R\setminus K\ne\varnothing\), the partition estimate
\eqref{partitionerror} on \(R\) gives
\(N(S_{R\setminus K})=P_R-P_K+o(B)\). Apply
Proposition~\ref{relative} to \(S_J,S_{R\setminus K}\).
Both entropies diverge and are bounded by \(H(S)\). The smaller
power is at most \(N(S_J)\), so by monotonicity
\[
            (1-o(1))N(S_J)\le N(S)-(P_R-P_K)+o(B)
                         =P_K+o(B).
\]
This bound is immediate if \(K=R\). Since \(N(S_J)\ge N(S_K)\),
we have \(N(S_J)\sim N(S_K)\). The entropy gain tends to zero,
so conditional Pinsker gives a translate of \(S_K\) within
\(o(1)\) of \(S_J\) in variation, as required. Uniqueness follows
by taking \(J=I\).
\end{proof}

\clearpage
\begingroup\raggedright
\endgroup
\end{document}